\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\PsiR}{\Psi}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Triv}{Triv}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title{Windows, Oscillation, and the Critical Line\\
for Dirichlet $L$-Functions}
\author{Chunping~Zeng\thanks{Department of Mathematics}}
\date{Preprint, November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\PsiR(y,\chi)$ be the von Mangoldt remainder attached to a primitive
Dirichlet character $\chi$, and let $\sigma_{0}(\chi)$ be the supremum of
the real parts of the nontrivial zeros of $L(s,\chi)$. We prove a syndetic
oscillation theorem: if $\sigma_{0}(\chi)>\tfrac12$ is attained by a zero,
then for every $\theta<\sigma_{0}(\chi)$, every $C<\infty$ and every
$\lambda>1$, each interval $[Y,Y^{\lambda}]$ with $Y$ sufficiently large
contains a point $y$ with $|\PsiR(y,\chi)|>C y^{\theta}$. The kernel width
is chosen canonically, so that the amplitude is an explicit function of the
rightmost zero alone and both the amplitude and the gap are independent of
$\theta$ and $C$; real zeros are covered by the same statement. Combining
this with the identity
$\sigma_{0}(\chi)=\inf\{\theta:\PsiR(y,\chi)=O(y^{\theta})\}$, proved here
from a smoothed explicit formula, we obtain an exact reformulation of the
critical-line assertion as a statement about the existence of long clean
windows. We then determine the logical strength of the arithmetic input
that such a reformulation requires: a bound
$|\PsiR(x,\chi)|\le A x^{1/2+\Gamma\varepsilon}$, uniform in $\chi$ and
valid for every $\varepsilon>0$, is equivalent to the critical-line
assertion itself, whereas the large sieve in its standard form implies no
pointwise exponent below $1$. The two halves of the programme are therefore
separated by an input of exactly the strength of the conclusion.
\end{abstract}



\section{Introduction}\label{sec:intro}

The functional equation
$\Lambda(s,\chi)=\varepsilon(\chi)\Lambda(1-s,\overline{\chi})$ has
$s\mapsto1-s$ as its involution, with fixed point $\tfrac12$. Consequently,
for a family of characters closed under conjugation, the assertion that all
nontrivial zeros lie on $\Re s=\tfrac12$ is equivalent to the one-sided
assertion that none lies in $\Re s>\tfrac12$ (Theorem~\ref{thm:onesided}).
The value $\tfrac12$ is supplied by symmetry; it is not the outcome of an
optimisation, and no manipulation of constants can move it.

A bound $|\PsiR(y,\chi)|\le C y^{\theta}$ valid for all $y\ge1$ forces
$L(s,\chi)\ne0$ in $\Re s>\theta$ (Theorem~\ref{thm:boundzerofree}).
Conversely, writing
\[
\sigma_{0}(\chi)=\sup\{\Re\rho:L(\rho,\chi)=0,\ 0<\Re\rho<1\},
\]
one has
$\sigma_{0}(\chi)=\inf\{\theta:\PsiR(y,\chi)=O(y^{\theta})\}$
(Proposition~\ref{prop:abscissa}). Hence a zero to the right of $\theta$
forces $|\PsiR(y,\chi)|>C y^{\theta}$ for arbitrarily large $y$. The
quantifier in that conclusion is weak: it asserts
\[
\forall Y_{0}\ \exists y>Y_{0}:\quad |\PsiR(y,\chi)|>C y^{\theta},
\]
and this is compatible with the existence of arbitrarily long intervals on
which the opposite inequality holds throughout
(Proposition~\ref{prop:weaknotwindow}). Any argument that opposes a
hypothetical zero to a supply of clean intervals must therefore use the
stronger conclusion
\[
\text{every sufficiently long window }[Y,Y^{\lambda}]\text{ contains a
point with }|\PsiR(y,\chi)|>C y^{\theta}.
\]

The first purpose of this paper is to prove that stronger conclusion, with
explicit constants, when $\sigma_{0}$ is attained. The proof has four
ingredients, each established below: a smoothed explicit formula whose zero
sum carries no factor $1/\rho$ (Section~\ref{sec:smoothed}); a kernel whose
Mellin transform is nonnegative real on the line $\Re s=\sigma_{0}$ after
removal of a phase (Lemma~\ref{lem:kernel}); syndetic phase alignment for
a finite set of frequencies, obtained from minimality of a linear flow on a
torus (Section~\ref{sec:torus}); and zero counting, which controls the
remaining zeros (Lemma~\ref{lem:tail}). The width of the kernel is fixed
once and for all in terms of the ordinate of the rightmost zero, which
makes the amplitude explicit and removes any nondegeneracy condition on the
width; the case of a real rightmost zero is included.

The second purpose is to fix the logical shape of the arithmetic half of
such a programme. Theorem~\ref{thm:windowcrit} reformulates the
critical-line assertion as the existence of clean windows.
Theorem~\ref{thm:strength} shows that the estimate which the arithmetic
half must deliver is not weaker than the conclusion: it is equivalent to
it. Proposition~\ref{prop:largesieve} computes what the large sieve actually
yields for an individual character, and
Proposition~\ref{prop:stretched} shows that a length budget of
stretched-exponential shape is vacuous at the scale in question.
Section~\ref{sec:positivity} records the structural reason: every
positivity input available in this circle of ideas is of averaged type, and
averaged positivity does not imply pointwise positivity.

Throughout, $\chi$ is a primitive Dirichlet character modulo $q$,
$\Lambda(n)$ is the von Mangoldt function, $\delta_{\chi}=1$ if $q=1$ and
$\delta_{\chi}=0$ otherwise, and
\[
\PsiR(y,\chi)=\sum_{n\le y}\Lambda(n)\chi(n)-\delta_{\chi}y\qquad(y\ge1).
\]
Zeros of $L(s,\chi)$ in the open strip $0<\Re s<1$ are called nontrivial.
For $C<\infty$ and $\theta\in\mathbb{R}$ we put
\[
S(\chi,C,\theta)=\{y\ge1:|\PsiR(y,\chi)|\le C y^{\theta}\}.
\]

\begin{definition}\label{def:window}
For $S\subseteq[1,\infty)$ and $\lambda>1$, say that $S$ has the
\emph{window property} at exponent $\lambda$ if
\[
\forall Y_{0}\ \exists Y\ge Y_{0}:\quad [Y,Y^{\lambda}]\subseteq S.
\]
\end{definition}

Write $W(\chi,\theta)$ for the assertion that $S(\chi,C,\theta)$ has the
window property at some exponent $\lambda>1$ for some $C<\infty$.

In the variable $u=\log y$ a window $[Y,Y^{\lambda}]$ becomes an interval of
length $(\lambda-1)\log Y$, which tends to infinity. This is the only
feature of windows that is used.

The classical facts used without proof are the Euler product and functional
equation of the completed $L$-function, the zero-counting bound
(Lemma~\ref{lem:zerocount}), the truncated explicit formula
(Theorem~\ref{thm:truncated}), the nonvanishing of $L(s,\chi)$ on
$\Re s=1$ in the quantitative form of the de la Vall\'ee Poussin zero-free
region, and the multiplicative large sieve
(Proposition~\ref{prop:largesieve}). Everything else is proved.

\section{Preliminaries and the one-sided reduction}\label{sec:prelim}

Let $a=a(\chi)\in\{0,1\}$ be defined by $\chi(-1)=(-1)^{a}$ and put
\begin{align*}
\Lambda(s,\chi)&=\Bigl(\frac{q}{\pi}\Bigr)^{\frac{s+a}{2}}
\Gamma\Bigl(\frac{s+a}{2}\Bigr)L(s,\chi),\\
\Lambda(s,\chi)&=\varepsilon(\chi)\Lambda(1-s,\overline{\chi}),
\qquad |\varepsilon(\chi)|=1.
\end{align*}
Note that $\overline{\chi}$ is primitive of the same conductor $q$.

\begin{lemma}\label{lem:euler}
For $\Re s>1$ one has $L(s,\chi)\ne0$. On $0<\Re s<1$ the zeros of
$\Lambda(\cdot,\chi)$ and the nontrivial zeros of $L(\cdot,\chi)$ coincide,
with multiplicities.
\end{lemma}

\begin{proof}
For $\Re s>1$ the Euler product $\prod_{p}(1-\chi(p)p^{-s})^{-1}$ converges
absolutely and no factor vanishes. The prefactor
$(q/\pi)^{(s+a)/2}\Gamma((s+a)/2)$ is holomorphic and zero-free on
$0<\Re s<1$: the gamma function has no zeros, and its poles occur at
$(s+a)/2\in\{0,-1,-2,\dots\}$, that is at $s\in\{-a,-a-2,\dots\}\subseteq(-\infty,0]$.
\end{proof}

\begin{lemma}\label{lem:reflect}
If $\rho$ is a nontrivial zero of $L(\cdot,\chi)$ of multiplicity $m$, then
$1-\rho$ is a nontrivial zero of $L(\cdot,\overline{\chi})$ of
multiplicity $m$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:euler}, $\Lambda(\rho,\chi)=0$, so the functional
equation gives $\Lambda(1-\rho,\overline{\chi})=0$. Since
$0<\Re(1-\rho)<1$, Lemma~\ref{lem:euler} applied to $\overline{\chi}$ makes
$1-\rho$ a nontrivial zero of $L(\cdot,\overline{\chi})$. As
$\varepsilon(\chi)\ne0$ and $s\mapsto1-s$ is biholomorphic, multiplicities
agree.
\end{proof}

\begin{theorem}[One-sided reduction]\label{thm:onesided}
Let $\mathcal{C}$ be a set of primitive characters closed under
conjugation. If no $L(\cdot,\chi)$ with $\chi\in\mathcal{C}$ has a zero in
$\Re s>\tfrac12$, then every nontrivial zero of every such $L$-function has
real part exactly $\tfrac12$.
\end{theorem}

\begin{proof}
Let $\rho$ be a nontrivial zero of $L(\cdot,\chi)$, $\chi\in\mathcal{C}$.
The hypothesis gives $\Re\rho\le\tfrac12$. By Lemma~\ref{lem:reflect},
$1-\rho$ is a nontrivial zero of $L(\cdot,\overline{\chi})$ with
$\overline{\chi}\in\mathcal{C}$, so $\Re(1-\rho)\le\tfrac12$, i.e.\
$\Re\rho\ge\tfrac12$.
\end{proof}

Closure under conjugation is essential: for non-real $\chi$ the functional
equation relates $\chi$ to $\overline{\chi}$, not to itself.

\begin{proposition}\label{prop:induced}
Let $\chi$ modulo $N$ be induced by the primitive character $\chi^{*}$
modulo $f$, $f\mid N$. Then
\[
L(s,\chi)=L(s,\chi^{*})\prod_{p\mid N,\,p\nmid f}\bigl(1-\chi^{*}(p)p^{-s}\bigr),
\]
and $L(\cdot,\chi)$ and $L(\cdot,\chi^{*})$ have the same zeros in
$0<\Re s<1$, with multiplicities.
\end{proposition}

\begin{proof}
The Euler products differ exactly at the primes dividing $N$ but not $f$.
A factor $1-\chi^{*}(p)p^{-s}$ vanishes if and only if
$\chi^{*}(p)p^{-s}=1$; since $|\chi^{*}(p)|\in\{0,1\}$ and
$|p^{-s}|=p^{-\Re s}$, this forces $|\chi^{*}(p)|=1$ and $\Re s=0$. Such
points lie outside the open strip.
\end{proof}

By Proposition~\ref{prop:induced} it suffices to treat primitive
characters.

\section{The abscissa of the remainder}\label{sec:abscissa}

\begin{lemma}\label{lem:abel}
Let $(a_{n})_{n\ge1}$ be complex numbers with
$\sum_{n}|a_{n}|n^{-\sigma}<\infty$ for some $\sigma>0$, and let
$A(y)=\sum_{n\le y}a_{n}$. Then for $\Re s>\sigma$,
\[
\sum_{n\ge1}a_{n}n^{-s}=s\int_{1}^{\infty}A(y)y^{-s-1}\,dy.
\]
\end{lemma}

\begin{proof}
Writing $c=\Re s$, Tonelli's theorem gives
\[
\int_{1}^{\infty}\sum_{n}|a_{n}|\mathbf{1}_{\{n\le y\}}y^{-c-1}\,dy
=\sum_{n}|a_{n}|\int_{n}^{\infty}y^{-c-1}\,dy
=\frac{1}{c}\sum_{n}|a_{n}|n^{-c}<\infty,
\]
so sum and integral may be interchanged. Since
$\int_{n}^{\infty}y^{-s-1}\,dy=\frac{n^{-s}}{s}$, the claim follows.
\end{proof}

Applying Lemma~\ref{lem:abel} to $a_{n}=\Lambda(n)\chi(n)$ with
$\sigma=1$ gives, for $\Re s>1$,
\[
-\frac{L'}{L}(s,\chi)=s\int_{1}^{\infty}\Bigl(\sum_{n\le y}\Lambda(n)\chi(n)\Bigr)y^{-s-1}\,dy.
\]

\begin{lemma}\label{lem:phi}
For $\Re s>1$ set
\[
\Phi(s,\chi)=-\frac{L'}{L}(s,\chi)-\frac{\delta_{\chi}}{s-1}-\delta_{\chi}.
\]
Then
\[
\Phi(s,\chi)=s\int_{1}^{\infty}\PsiR(y,\chi)y^{-s-1}\,dy.
\]
Moreover $\Phi(\cdot,\chi)$ is meromorphic on $\Re s>0$ and holomorphic
there except for simple poles at the nontrivial zeros of $L(\cdot,\chi)$,
the residue at a zero of multiplicity $m$ being $-m$.
\end{lemma}

\begin{proof}
For $\Re s>1$,
\[
s\int_{1}^{\infty}\delta_{\chi}y\cdot y^{-s-1}\,dy
=\delta_{\chi}\frac{s}{s-1}=\delta_{\chi}+\frac{\delta_{\chi}}{s-1},
\]
and subtracting this from the previous display gives the identity. For the
second claim, $L(\cdot,\chi)$ is holomorphic on $\Re s>0$ (entire if
$q>1$; for $q=1$ it is $\zeta$, whose only pole is at $s=1$). Hence
$-L'/L$ is meromorphic there, with poles precisely at the zeros of $L$, of
residue $-m$ at a zero of multiplicity $m$, and, when $q=1$, a pole of
residue $+1$ at $s=1$. The trivial zeros lie in $\Re s\le0$. Subtracting
$\frac{\delta_{\chi}}{s-1}$ removes the pole at $s=1$.
\end{proof}

\begin{theorem}\label{thm:boundzerofree}
Let $\chi$ be primitive and suppose $|\PsiR(y,\chi)|\le C y^{\theta}$ for
all $y\ge1$, where $C<\infty$ and $\theta\in(0,1)$. Then $L(s,\chi)$ has no
zero with $\Re s>\theta$.
\end{theorem}

\begin{proof}
Let $K\subset\{\Re s>\theta\}$ be compact and
$\eta=\min_{s\in K}(\Re s-\theta)>0$. For $s\in K$,
\[
\Bigl|s\int_{1}^{\infty}\PsiR(y,\chi)y^{-s-1}\,dy\Bigr|
\le\Bigl(\sup_{K}|s|\Bigr)C\int_{1}^{\infty}y^{\theta-\Re s-1}\,dy
\le\frac{C\sup_{K}|s|}{\eta}.
\]
The truncated integrals $\int_{1}^{R}$ are entire in $s$ and converge
uniformly on $K$; by Morera's theorem the right-hand side of the identity
in Lemma~\ref{lem:phi} is holomorphic on $\Re s>\theta$. Hence
$\Phi(\cdot,\chi)$ is holomorphic there, and so is $-L'/L$ on
$\{\Re s>\theta\}\setminus\{1\}$, while at $s=1$ its singular part is
exactly $\frac{\delta_{\chi}}{s-1}$. Since $L(\cdot,\chi)$ is holomorphic
on $\Re s>0$ and $-L'/L$ has no pole at a point of $\{\Re s>\theta\}$
other than $s=1$, $L$ has no zero there.
\end{proof}

\begin{lemma}[classical]\label{lem:zerocount}
Let $N(T,\chi)$ be the number of nontrivial zeros of $L(\cdot,\chi)$ with
$|\Im\rho|\le T$, counted with multiplicity. Then
$N(T,\chi)\ll T\log(qT)$ for $T\ge2$, with an absolute implied constant.
Consequently
\[
\sum_{|\Im\rho|\le T}\frac{1}{|\rho|}\ll\log^{2}(qT),\qquad
\sum_{|\Im\rho|>T}\frac{1}{|\Im\rho|^{2}}\ll\frac{\log(qT)}{T}.
\]
\end{lemma}

\begin{proof}
The counting bound is classical; it follows from Jensen's formula applied
to $(s-1)\Lambda(s,\chi)$ on a disc of radius $T+2$ centred at $2+it$, the
functional equation and Stirling's formula giving
$\log|\Lambda|\ll T\log(qT)$ on the boundary. Both sums follow by partial
summation; for the second,
\[
\sum_{|\Im\rho|>T}|\Im\rho|^{-2}\le\int_{T}^{\infty}2u^{-3}N(u,\chi)\,du
\ll\frac{\log(qT)}{T}.
\]
For the first, partial summation against $N(u,\chi)$ gives
$\sum_{|\Im\rho|\le T}|\rho|^{-1}\ll\log^{2}(qT)$, the zeros of bounded
ordinate contributing $O(\log q)$.
\end{proof}

\begin{theorem}[Truncated explicit formula; classical]\label{thm:truncated}
Let $\chi$ be primitive modulo $q$ and let $y\ge2$ not be a prime power.
With $T=y$,
\[
\PsiR(y,\chi)=-\sum_{|\Im\rho|\le T}\frac{y^{\rho}}{\rho}+O(\log^{2}(qy)),
\]
the sum being over nontrivial zeros with multiplicity and the implied
constant absolute.
\end{theorem}

This is the standard explicit formula with truncation at height $T$,
obtained by truncated Perron inversion and a contour shift; the choice
$T=y$ makes the truncation error $O(\log^{2}(qy))$. The structural feature
of importance below is that the error is polylogarithmic, whereas a zero of
real part $\sigma$ contributes a term of size $y^{\sigma}$.

\begin{proposition}\label{prop:abscissa}
Let $\alpha(\chi)=\inf\{\theta\in\mathbb{R}:\PsiR(y,\chi)=O(y^{\theta})\}$.
Then
\[
\alpha(\chi)=\limsup_{y\to\infty}\frac{\log|\PsiR(y,\chi)|}{\log y}
=\sigma_{0}(\chi),
\]
with the convention $\log0=-\infty$.
\end{proposition}

\begin{proof}
Write $L^{*}$ for the displayed limit superior. For each $\varepsilon>0$
one has $|\PsiR(y,\chi)|\le y^{L^{*}+\varepsilon}$ for $y$ large, and
$\PsiR$ is bounded on bounded intervals, so $\alpha\le L^{*}+\varepsilon$;
conversely $\PsiR(y,\chi)=O(y^{\theta})$ gives
$\frac{\log|\PsiR(y,\chi)|}{\log y}\le\theta+o(1)$, whence
$L^{*}\le\alpha$. Thus $\alpha=L^{*}$.

If $\sigma_{0}>\alpha$, choose $\theta$ with $\alpha<\theta<\sigma_{0}$.
By definition of the infimum there is $\theta'<\theta$ with
$\PsiR(y,\chi)=O(y^{\theta'})$, hence also $O(y^{\theta})$;
Theorem~\ref{thm:boundzerofree} then excludes zeros with $\Re\rho>\theta$, a
contradiction. So $\sigma_{0}\le\alpha$.

Conversely, Theorem~\ref{thm:truncated} and Lemma~\ref{lem:zerocount} give,
for $y$ not a prime power,
\[
|\PsiR(y,\chi)|
\le y^{\sigma_{0}}\sum_{|\Im\rho|\le y}\frac{1}{|\rho|}+O(\log^{2}(qy))
\ll y^{\sigma_{0}}\log^{2}(qy).
\]
For $y\in[n,n+1)$ choose a non-prime-power $y'$ in the same interval; then
$|\PsiR(y,\chi)|\le|\PsiR(y',\chi)|\log y$, so the bound holds for all
$y\ge2$. Hence $\PsiR(y,\chi)=O(y^{\sigma_{0}+\varepsilon})$ for every
$\varepsilon>0$ and $\alpha\le\sigma_{0}$.
\end{proof}

Proposition~\ref{prop:abscissa} yields the weak conclusion whenever
$\sigma_{0}(\chi)>\theta$. It does not yield the window conclusion; see
Section~\ref{sec:windows}.

\section{A smoothed explicit formula}\label{sec:smoothed}

The truncated formula of Theorem~\ref{thm:truncated} carries a factor
$1/\rho$ at each zero, which makes a lower bound for the zero sum delicate.
A smoothed version removes it.

\begin{definition}\label{def:kernel}
Let $H(v)=(1-|v|)_{+}$. For $L>0$ and $u_{0}\in\mathbb{R}$ put
\[
h(u)=\frac{1}{L}H\Bigl(\frac{u-u_{0}}{L}\Bigr),\qquad
g(y)=h(\log y)y^{-\sigma}\quad(y>0),
\]
where $\sigma\in(0,1)$ is fixed. Then $h\ge0$,
$\int_{\mathbb{R}}h=1$, $\supp h=[u_{0}-L,u_{0}+L]$ and
$\int_{\mathbb{R}}|h'|=2/L$. Write
\[
w(u)=\sigma h(u)-h'(u),\qquad \int_{\mathbb{R}}|w|\le\sigma+2/L.
\]
\end{definition}

\begin{lemma}\label{lem:kernel}
Let $G(s)=\int_{0}^{\infty}g(y)y^{s-1}\,dy$ and
$F(z)=\bigl(\frac{\sinh(z/2)}{z/2}\bigr)^{2}$ with $F(0)=1$. Then $G$ is
entire and
\[
G(s)=e^{(s-\sigma)u_{0}}F\bigl((s-\sigma)L\bigr).
\]
Moreover:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item for $\gamma\in\mathbb{R}$,
$G(\sigma+i\gamma)=e^{i\gamma u_{0}}\Bigl(\frac{\sin(\gamma L/2)}{\gamma L/2}\Bigr)^{2}$,
so that $e^{-i\gamma u_{0}}G(\sigma+i\gamma)\in[0,1]$;
\item $|F(z)|\le e^{|\Re z|}$ for all $z$, and
$|F(z)|\le\frac{4e^{|\Re z|}}{|z|^{2}}$ for $z\ne0$;
\item for $\beta\in(0,1)$ and $\gamma\ne0$,
$|G(\beta+i\gamma)|\le e^{(\beta-\sigma)u_{0}}\cdot\frac{4e^{|\beta-\sigma|L}}{L^{2}\gamma^{2}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Substituting $u=u_{0}+Lv$ in
$G(s)=\int_{\mathbb{R}}h(u)e^{(s-\sigma)u}\,du$ gives
\[
G(s)=e^{(s-\sigma)u_{0}}\int_{-1}^{1}(1-|v|)e^{(s-\sigma)Lv}\,dv.
\]
With $z=(s-\sigma)L$,
\[
\int_{-1}^{1}(1-|v|)e^{zv}\,dv
=2\int_{0}^{1}(1-v)\cosh(zv)\,dv
=\frac{2(\cosh z-1)}{z^{2}}
=\Bigl(\frac{\sinh(z/2)}{z/2}\Bigr)^{2},
\]
where the middle equality follows from
$\int_{0}^{1}\cosh(zv)\,dv=\frac{\sinh z}{z}$ and
$\int_{0}^{1}v\cosh(zv)\,dv=\frac{\sinh z}{z}-\frac{\cosh z-1}{z^{2}}$.
Entirety is clear since $h$ has compact support.

(i) For $z=i\gamma L$ one has $\sinh(i\gamma L/2)=i\sin(\gamma L/2)$, so
$F(i\gamma L)=\bigl(\frac{\sin(\gamma L/2)}{\gamma L/2}\bigr)^{2}\in[0,1]$.

(ii) The first bound is
$|F(z)|\le\int_{-1}^{1}(1-|v|)e^{|\Re z||v|}\,dv\le e^{|\Re z|}$, since
$\int_{-1}^{1}(1-|v|)\,dv=1$. For the second,
$|\sinh(z/2)|\le e^{|\Re z|/2}$ gives
$|F(z)|\le\bigl(2\frac{e^{|\Re z|/2}}{|z|}\bigr)^{2}$.

(iii) Combine the formula for $G$ with (ii), using
$|\beta-\sigma+i\gamma|\ge|\gamma|$.
\end{proof}

The nonnegativity in (i) is the only positivity the argument uses, and it
is an identity, not an inequality.

\begin{lemma}\label{lem:smoothed}
Let $\sigma\in(0,1)$, $L>0$ and $u_{0}>L$, and let $h,G,w$ be as in
Definition~\ref{def:kernel} and Lemma~\ref{lem:kernel}. Let
$\Triv(\chi)$ denote the set of trivial zeros of $L(\cdot,\chi)$, that is
$\{-a-2n:n\ge0\}$ for $q>1$ and $\{-2n:n\ge1\}$ for $q=1$. Then
\[
\int_{\mathbb{R}}\PsiR(e^{u},\chi)e^{-\sigma u}w(u)\,du
=-\sum_{\rho}G(\rho)-\sum_{s_{*}\in\Triv(\chi)}G(s_{*}),
\]
the first sum being over nontrivial zeros with multiplicity and absolutely
convergent. Furthermore
\[
\Bigl|\sum_{s_{*}\in\Triv(\chi)}G(s_{*})\Bigr|
\le\frac{e^{-\sigma(u_{0}-L)}}{1-e^{-2(u_{0}-L)}}.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the Dirichlet series side.} Fix $c>1$. By
Lemma~\ref{lem:kernel}(ii)--(iii), $|G(c+it)|\ll(1+|t|)^{-2}$, so
$\int_{\mathbb{R}}|G(c+it)|\,dt<\infty$. Since $g$ is continuous, piecewise
$C^{1}$ and compactly supported in $(1,\infty)$, Mellin inversion gives
$g(n)=(2\pi i)^{-1}\int_{(c)}G(s)n^{-s}\,ds$ for every $n\ge1$. As
$\sum_{n}\Lambda(n)n^{-c}<\infty$, we may interchange sum and integral:
\[
\sum_{n\ge1}\Lambda(n)\chi(n)g(n)
=\frac{1}{2\pi i}\int_{(c)}\Bigl(-\frac{L'}{L}(s,\chi)\Bigr)G(s)\,ds.
\]

\emph{Step 2: contour shift.} Move the contour to $\Re s=-K$ along a
rectangle with horizontal sides at heights $\pm T$, choosing $T$ away from
zero ordinates so that $|L'/L(\sigma'+iT)|\ll\log^{2}(qT)$ uniformly for
$-K\le\sigma'\le c$. The horizontal contributions are
$O\bigl(\frac{\log^{2}(qT)}{T}\bigr)\to0$ as $T\to\infty$, by the
$(1+|t|)^{-2}$ decay of $G$. On the left edge,
Lemma~\ref{lem:kernel}(ii) gives
\[
|G(-K+it)|\le\frac{4e^{-(K+\sigma)(u_{0}-L)}}{L^{2}\bigl((K+\sigma)^{2}+t^{2}\bigr)},
\]
so
$\int_{\mathbb{R}}|G(-K+it)|\,dt\le\frac{4\pi e^{-(K+\sigma)(u_{0}-L)}}{L^{2}(K+\sigma)}$.
Since $u_{0}>L$ and $|L'/L(-K+it)|\ll\log(q(K+|t|))$ by the functional
equation and Stirling's formula, the left edge contributes
$O\bigl(K\log(qK)e^{-(K+\sigma)(u_{0}-L)}\bigr)\to0$ as $K\to\infty$
through values avoiding poles.

The residues enclosed are: $+\delta_{\chi}G(1)$ at $s=1$, present only for
$q=1$, where $-\zeta'/\zeta$ has residue $+1$; $-mG(\rho)$ at each
nontrivial zero of multiplicity $m$; and $-G(s_{*})$ at each trivial zero.
For $a=1$ the point $s=0$ is not a zero of $L(\cdot,\chi)$ and $-L'/L$ is
regular there; for $a=0$ and $q>1$ the point $s=0$ is the trivial zero with
$n=0$; for $q=1$ the point $s=0$ is not a zero, since $\zeta(0)=-\tfrac12$.
Letting $T,K\to\infty$ yields
\[
\sum_{n\ge1}\Lambda(n)\chi(n)g(n)
=\delta_{\chi}G(1)-\sum_{\rho}G(\rho)-\sum_{s_{*}\in\Triv(\chi)}G(s_{*}).
\]
Absolute convergence of the zero sum follows from
Lemma~\ref{lem:kernel}(iii) and $\sum_{\rho}|\Im\rho|^{-2}<\infty$
(Lemma~\ref{lem:zerocount}).

\emph{Step 3: partial summation.} Put $A(y)=\sum_{n\le y}\Lambda(n)\chi(n)$.
Since $g$ is continuous, piecewise $C^{1}$ and supported in
$[e^{u_{0}-L},e^{u_{0}+L}]\subset(1,\infty)$,
\[
\sum_{n\ge1}\Lambda(n)\chi(n)g(n)=-\int_{1}^{\infty}A(y)g'(y)\,dy.
\]
From $g'(y)=y^{-\sigma-1}\bigl(h'(\log y)-\sigma h(\log y)\bigr)$ and the
substitution $u=\log y$,
\[
-\int_{1}^{\infty}A(y)g'(y)\,dy
=\int_{\mathbb{R}}A(e^{u})e^{-\sigma u}w(u)\,du.
\]
Now $A(e^{u})=\PsiR(e^{u},\chi)+\delta_{\chi}e^{u}$, and integration by
parts gives
\[
\int_{\mathbb{R}}e^{(1-\sigma)u}w(u)\,du
=\sigma\int_{\mathbb{R}}e^{(1-\sigma)u}h(u)\,du
+(1-\sigma)\int_{\mathbb{R}}e^{(1-\sigma)u}h(u)\,du
=G(1).
\]
Thus the term $\delta_{\chi}G(1)$ produced by partial summation cancels
the residue at $s=1$, and the identity follows.

\emph{Step 4: the trivial zeros.} By Lemma~\ref{lem:kernel}(ii),
$|G(-a-2n)|\le e^{-(a+2n+\sigma)u_{0}}e^{(a+2n+\sigma)L}
=e^{-(a+2n+\sigma)(u_{0}-L)}$. Summing the geometric series and using
$a\ge0$, and noting that $\Triv(\chi)$ is contained in
$\{-a-2n:n\ge0\}$, gives the stated bound.
\end{proof}

\section{Syndetic recurrence on a torus}\label{sec:torus}

Let $\mathbb{T}=(\mathbb{R}/2\pi\mathbb{Z})^{m}$. The following is the
standard consequence of minimality; the uniformity in the starting point is
exactly what the application requires.

\begin{lemma}\label{lem:torus}
Let $\omega=(\omega_{1},\dots,\omega_{m})\in\mathbb{R}^{m}$ and let $H$ be
the closure of $\{u\omega\bmod 2\pi:u\in\mathbb{R}\}$ in $\mathbb{T}$. Then
$H$ is a compact subgroup, every orbit $\{h+u\omega:u\in\mathbb{R}\}$ with
$h\in H$ is dense in $H$, and for every nonempty open $U\subseteq H$ there
is $Q<\infty$, depending only on $\omega$ and $U$, such that every interval
of length $Q$ in $\mathbb{R}$ contains a point $u$ with
$u\omega\in U$.
\end{lemma}

\begin{proof}
The set $\{u\omega\}$ is a subgroup of $\mathbb{T}$, so its closure $H$ is a
closed subgroup, hence compact. The orbit of $0$ is dense in $H$ by
definition. For $h\in H$, translation by $h$ is a homeomorphism of $H$ onto
itself, so $h+\{u\omega\}$ is dense in $h+H=H$; this is the orbit of $h$.

Let $U\subseteq H$ be nonempty and open. Density of every orbit means that
for each $h\in H$ there is $v\in\mathbb{R}$ with $h+v\omega\in U$, i.e.\
$h\in U-v\omega$. Hence $H=\bigcup_{v\in\mathbb{R}}(U-v\omega)$, an open
cover; by compactness there are $v_{1},\dots,v_{r}$ with
$H=\bigcup_{j}(U-v_{j}\omega)$. Put
$Q=\max_{j}v_{j}-\min_{j}v_{j}$. Given an interval $[a,a+Q]$, set
$u^{*}=a-\min_{j}v_{j}$. Then $u^{*}\omega\in H$, so
$(u^{*}+v_{j})\omega\in U$ for some $j$, and $u^{*}+v_{j}\in[a,a+Q]$.
\end{proof}

\begin{corollary}\label{cor:phase}
Let $\gamma_{1},\dots,\gamma_{m}\in\mathbb{R}$, let $H$ be the closure of
$\{u(\gamma_{1},\dots,\gamma_{m})\bmod 2\pi\}$, and let
$\delta\in(0,1)$. There is $Q<\infty$, depending only on the $\gamma_{j}$
and $\delta$, such that every interval of length $Q$ in $\mathbb{R}$
contains a point $u$ with
\[
\bigl|e^{i\gamma_{j}u}-1\bigr|<\delta\qquad(1\le j\le m).
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:torus} with $\omega=(\gamma_{1},\dots,\gamma_{m})$ and
$U=\{x\in H:|e^{ix_{j}}-1|<\delta\text{ for all }j\}$, which is open in $H$
and contains $0$.
\end{proof}

The gap $Q$ depends on the frequencies, on $\delta$ and on the target, but
not on the location of the interval. This uniformity is what converts the
weak conclusion into the window conclusion.

\section{The oscillation theorem}\label{sec:oscillation}

Throughout this section $\chi$ is primitive modulo $q$ and
$\sigma_{0}=\sigma_{0}(\chi)>\tfrac12$ is attained: there is a nontrivial
zero $\rho_{0}=\sigma_{0}+it$. By the classical zero-free region
$\sigma_{0}<1$, so $\sigma_{0}\in(\tfrac12,1)$. The case $t=0$ is allowed.

Fix the width canonically by
\[
L=\begin{cases}
\pi/(2|t|) & \text{if } t\ne0,\\
1 & \text{if } t=0,
\end{cases}
\qquad
w_{0}=\Bigl(\frac{\sin(tL/2)}{tL/2}\Bigr)^{2}
=\begin{cases}
\frac{8}{\pi^{2}} & \text{if } t\ne0,\\
1 & \text{if } t=0.
\end{cases}
\]
Indeed for $t\ne0$ one has $tL/2=\pm\tfrac{\pi}{4}$, whence
$w_{0}=\bigl(\frac{2\sqrt2}{\pi}\bigr)^{2}=\frac{8}{\pi^{2}}>0$; and
$w_{0}=1$ when $t=0$. With this choice no nondegeneracy condition on $L$ is
needed, and $G(\rho_{0})=e^{itu_{0}}w_{0}$ by
Lemma~\ref{lem:kernel}(i). Put
\[
c_{0}=\frac{w_{0}}{8(\sigma_{0}+2/L)}
=\begin{cases}
\frac{1}{\pi^{2}\sigma_{0}+4\pi|t|} & \text{if } t\ne0,\\[2mm]
\frac{1}{8(\sigma_{0}+2)} & \text{if } t=0.
\end{cases}
\]

\begin{lemma}\label{lem:tail}
With $\sigma=\sigma_{0}$ and $L$ as above there is
$T_{1}\ge\max\{2,|t|\}$, depending only on $q,L,w_{0}$, such that
\[
\sum_{|\Im\rho|>T_{1}}|G(\rho)|\le\frac{w_{0}}{8}
\qquad\text{for every } u_{0}>0.
\]
\end{lemma}

\begin{proof}
Every nontrivial zero satisfies $\beta=\Re\rho\le\sigma_{0}$ and
$|\beta-\sigma_{0}|<1$. For $u_{0}>0$ we have
$e^{(\beta-\sigma_{0})u_{0}}\le1$, so Lemma~\ref{lem:kernel}(iii) gives,
for $|\Im\rho|\ge1$,
\[
|G(\rho)|\le\frac{4e^{L}}{L^{2}|\Im\rho|^{2}}.
\]
By Lemma~\ref{lem:zerocount},
$\sum_{|\Im\rho|>T_{1}}|\Im\rho|^{-2}\ll\frac{\log(qT_{1})}{T_{1}}\to0$
as $T_{1}\to\infty$. Choose $T_{1}\ge\max\{2,|t|\}$ so that the resulting
bound is at most $w_{0}/8$; then $\rho_{0}$ lies in the finite set
$\mathcal{F}$ below.
\end{proof}

Here the hypothesis that $\sigma_{0}$ is attained is used, and it is the
only place where it is used: the inequality
$e^{(\beta-\sigma_{0})u_{0}}\le1$ holds for every zero by definition of
$\sigma_{0}$, but $\mathcal{F}$ is nonempty only if the supremum is a
maximum. See Section~\ref{sec:attainment}.

Let
\[
\mathcal{F}=\{\rho:\Re\rho=\sigma_{0},\ |\Im\rho|\le T_{1}\},
\]
a finite set by Lemma~\ref{lem:zerocount}, containing $\rho_{0}$. List its
elements with multiplicity as $\rho_{1},\dots,\rho_{m}$, with ordinates
$\gamma_{1},\dots,\gamma_{m}$, and put
\[
w_{j}=\Bigl(\frac{\sin(\gamma_{j}L/2)}{\gamma_{j}L/2}\Bigr)^{2}\in[0,1],
\qquad\text{so that }\sum_{j=1}^{m}w_{j}\ge w_{0}.
\]
By Lemma~\ref{lem:kernel}(i),
$G(\rho_{j})=e^{i\gamma_{j}u_{0}}w_{j}$. Let
\[
\mathcal{F}'=\{\rho:\Re\rho<\sigma_{0},\ |\Im\rho|\le T_{1}\},\qquad
\eta=\min_{\rho\in\mathcal{F}'}(\sigma_{0}-\Re\rho)>0,
\]
with $\eta=1$ if $\mathcal{F}'=\varnothing$; $\mathcal{F}'$ is finite.

\begin{theorem}[Syndetic oscillation]\label{thm:oscillation}
Let $\sigma_{0}=\sigma_{0}(\chi)>\tfrac12$ be attained, let $L,w_{0},T_{1}$
be as above, and let $Q$ be the gap supplied by
Corollary~\ref{cor:phase} for the frequencies
$\gamma_{1},\dots,\gamma_{m}$ and $\delta=\tfrac12$. Put
$c_{0}=\frac{w_{0}}{8(\sigma_{0}+2/L)}$. There is $U<\infty$, depending
only on $\chi$ and $L$, such that for every $a\ge U$ the interval
$[a,a+Q+2L]$ contains a point $u$ with
\[
\bigl|\PsiR(e^{u},\chi)\bigr|\ge c_{0}e^{\sigma_{0}u}.
\]
\end{theorem}

\begin{proof}
Let $a\ge U$, where $U$ is chosen below. Apply
Corollary~\ref{cor:phase} to the interval $[a+L,a+L+Q]$: it yields
$u_{0}\in[a+L,a+L+Q]$ such that
$|e^{i\gamma_{j}u_{0}}-1|<\tfrac12$ for all $j$. Then
\[
\Bigl|\sum_{\rho\in\mathcal{F}}G(\rho)\Bigr|
=\Bigl|\sum_{j}w_{j}+\sum_{j}w_{j}\bigl(e^{i\gamma_{j}u_{0}}-1\bigr)\Bigr|
\ge\Bigl(1-\frac12\Bigr)\sum_{j}w_{j}\ge\frac{w_{0}}{2}.
\]
By Lemma~\ref{lem:tail} the zeros with $|\Im\rho|>T_{1}$ contribute at most
$w_{0}/8$ in absolute value. For $\rho\in\mathcal{F}'$,
Lemma~\ref{lem:kernel}(ii) gives
$|G(\rho)|\le e^{(\Re\rho-\sigma_{0})u_{0}}e^{L}\le e^{L}e^{-\eta u_{0}}$,
so
\[
\sum_{\rho\in\mathcal{F}'}|G(\rho)|
\le|\mathcal{F}'|e^{L}e^{-\eta u_{0}}
\le\frac{w_{0}}{8}
\]
once $u_{0}\ge\eta^{-1}\log\bigl(8|\mathcal{F}'|e^{L}/w_{0}\bigr)$. By
Lemma~\ref{lem:smoothed} the trivial zeros contribute at most $w_{0}/8$ once
$u_{0}$ is large and $u_{0}-L\to\infty$. Choose $U$ so that both conditions
hold for all $u_{0}\ge U+L$; note $u_{0}\ge a+L\ge U+L>L$. Every
nontrivial zero lies in $\mathcal{F}$, in $\mathcal{F}'$, or has
$|\Im\rho|>T_{1}$, so
\[
\Bigl|\sum_{\rho}G(\rho)+\sum_{s_{*}\in\Triv(\chi)}G(s_{*})\Bigr|
\ge\frac{w_{0}}{2}-3\cdot\frac{w_{0}}{8}=\frac{w_{0}}{8}.
\]
By Lemma~\ref{lem:smoothed} with $\sigma=\sigma_{0}$,
\[
\Bigl|\int_{\mathbb{R}}\PsiR(e^{u},\chi)e^{-\sigma_{0}u}w(u)\,du\Bigr|
\ge\frac{w_{0}}{8}.
\]
Since $\supp w\subseteq[u_{0}-L,u_{0}+L]$ and
$\int|w|\le\sigma_{0}+2/L$, there exists
$u\in[u_{0}-L,u_{0}+L]$ with
\[
|\PsiR(e^{u},\chi)|e^{-\sigma_{0}u}
\ge\frac{w_{0}/8}{\sigma_{0}+2/L}=c_{0}.
\]
Finally $u\in[u_{0}-L,u_{0}+L]\subseteq[a,a+Q+2L]$.
\end{proof}

\begin{corollary}\label{cor:window}
Let $\sigma_{0}(\chi)>\tfrac12$ be attained, and let
$\theta\in(\tfrac12,\sigma_{0})$, $C<\infty$ and $\lambda>1$. There is
$Y_{1}<\infty$ such that every window $[Y,Y^{\lambda}]$ with $Y\ge Y_{1}$
contains a point $y$ with $|\PsiR(y,\chi)|>C y^{\theta}$. In particular
$S(\chi,C,\theta)$ contains no window $[Y,Y^{\lambda}]$ with $Y\ge Y_{1}$,
at any exponent $\lambda>1$.
\end{corollary}

\begin{proof}
With $c_{0}$ as in Theorem~\ref{thm:oscillation},
$c_{0}e^{\sigma_{0}u}>Ce^{\theta u}$ holds whenever
\[
u>U_{1}:=\frac{\max\{0,\log(C/c_{0})\}}{\sigma_{0}-\theta}.
\]
Put
\[
Y_{1}=\exp\Bigl(\max\{U,U_{1}\}+\frac{Q+2L}{\lambda-1}\Bigr).
\]
In the variable $u=\log y$ the window $[Y,Y^{\lambda}]$ becomes an interval
of length $(\lambda-1)\log Y\ge Q+2L$ starting at
$\log Y\ge\max\{U,U_{1}\}$; it therefore contains a subinterval
$[a,a+Q+2L]$ with $a\ge\max\{U,U_{1}\}$, and
Theorem~\ref{thm:oscillation} supplies the required point.
\end{proof}

\begin{remark}\label{rem:amplitude}
The amplitude $c_{0}$ and the gap $Q+2L$ are independent of $\theta$ and
$C$; those parameters enter only the threshold $Y_{1}$. The exponent
$\sigma_{0}$ in the conclusion is the real part of an actual zero, and no
limiting procedure in $\theta$ is performed. The conclusion is an
absolute-value statement, and this is forced by the method: the derived
weight $w=\sigma h-h'$ changes sign, so a lower bound for
$\bigl|\int\PsiR e^{-\sigma u}w\bigr|$ localises a point of large
$|\PsiR|$ but does not determine its sign. A compactly supported
nonnegative weight cannot have bounded logarithmic derivative at the edge
of its support, which is why no attempt is made to render $w$ pointwise
nonnegative.
\end{remark}

\section{Windows and unboundedness}\label{sec:windows}

\begin{proposition}\label{prop:weaknotwindow}
There exist $S\subseteq[1,\infty)$ and $\lambda>1$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $S$ has the window property at exponent $\lambda$;
\item for every $Y_{0}$ there is $y>Y_{0}$ with $y\notin S$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\lambda=2$ and $A_{k}=\exp(e^{k})$ for $k\ge1$, and set
\[
S=\bigcup_{k\ge1}\bigl[A_{k},A_{k}^{2}\bigr],
\qquad
B=\bigl\{\exp\bigl(\tfrac52e^{k}\bigr):k\ge1\bigr\}.
\]
Since $2<\tfrac52<e$,
\[
A_{k}^{2}=\exp(2e^{k})<\exp\bigl(\tfrac52e^{k}\bigr)
<\exp(e\cdot e^{k})=A_{k+1},
\]
so each point of $B$ lies strictly between the $k$-th window and the
$(k+1)$-st, whence $B\cap S=\varnothing$. As $B$ is unbounded, (ii) holds.
Given $Y_{0}$, choose $k$ with $A_{k}\ge Y_{0}$; then
$[A_{k},A_{k}^{2}]\subseteq S$, giving (i).
\end{proof}

Consequently the weak conclusion, which is all that
Proposition~\ref{prop:abscissa} provides, is logically compatible with
$W(\chi,\theta)$: no formal consequence of it alone can exclude the window
property. An argument opposing a hypothetical zero to a supply of clean
windows requires a recurrence statement of the form supplied by
Theorem~\ref{thm:oscillation}.

\begin{theorem}[Window criterion]\label{thm:windowcrit}
Let $\mathcal{C}$ be a set of primitive characters closed under
conjugation.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item If every nontrivial zero of every $L(\cdot,\chi)$,
$\chi\in\mathcal{C}$, has real part $\tfrac12$, then $W(\chi,\theta)$
holds for every $\chi\in\mathcal{C}$ and every $\theta>\tfrac12$.
\item Suppose $W(\chi,\theta)$ holds for every $\chi\in\mathcal{C}$ and
every $\theta>\tfrac12$, and suppose that for each
$\chi\in\mathcal{C}$ with $\sigma_{0}(\chi)>\tfrac12$ the supremum
$\sigma_{0}(\chi)$ is attained by a zero. Then every nontrivial zero of
every $L(\cdot,\chi)$, $\chi\in\mathcal{C}$, has real part $\tfrac12$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) If $\sigma_{0}(\chi)\le\tfrac12$ then
Proposition~\ref{prop:abscissa} gives
$\PsiR(y,\chi)\ll y^{1/2}\log^{2}(qy)$, hence
$|\PsiR(y,\chi)|\le C y^{\theta}$ for all $y\ge1$ with
$C=C(\chi,\theta)$. Thus $S(\chi,C,\theta)=[1,\infty)$ and the window
property holds at every exponent.

(ii) Suppose some $\chi\in\mathcal{C}$ has
$\sigma_{0}(\chi)>\tfrac12$. By hypothesis $\sigma_{0}(\chi)$ is
attained. Choose $\theta$ with $\tfrac12<\theta<\sigma_{0}(\chi)$. By
assumption $W(\chi,\theta)$ holds, i.e.\ $S(\chi,C,\theta)$ has the
window property at some exponent $\lambda>1$ for some $C<\infty$; this
contradicts Corollary~\ref{cor:window}. Hence
$\sigma_{0}(\chi)\le\tfrac12$ for all $\chi\in\mathcal{C}$, and
Theorem~\ref{thm:onesided} gives real part exactly $\tfrac12$.
\end{proof}

\subsection{Where attainment is used, and what remains}\label{sec:attainment}

The proof of Theorem~\ref{thm:oscillation} uses attainment at a single
step: in Lemma~\ref{lem:tail}, the inequality
$e^{(\beta-\sigma_{0})u_{0}}\le1$ for every zero $\rho=\beta+i\gamma$ is
automatic, but the finite set $\mathcal{F}$ of zeros of real part exactly
$\sigma_{0}$ is nonempty only if the supremum is attained. Two alternatives
fail for the following reasons.

If $\sigma_{0}$ is not attained and one takes
$\sigma=\Re\rho_{0}<\sigma_{0}$ for some zero $\rho_{0}$, then the zeros
with $\Re\rho>\sigma$ contribute factors $e^{(\Re\rho-\sigma)u_{0}}$ which
grow without bound as $u_{0}\to\infty$, while the damping supplied by
Lemma~\ref{lem:kernel}(iii) is fixed once $L$ is fixed; the ratio of the
tail to the target term is unbounded. Increasing $L$ suppresses the tail
but also suppresses the target, whose modulus carries the factor
$\bigl(\frac{\sin(tL/2)}{tL/2}\bigr)^{2}$. If instead one takes
$\sigma=\sigma_{0}$ with $\sigma_{0}$ not attained, then
$\Re\rho<\sigma_{0}$ strictly for every zero, so every $G(\rho)$ tends to
$0$ as $u_{0}\to\infty$ and no positive lower bound for the zero sum is
available.

\begin{problem}\label{prob:attainment}
Let $\chi$ be primitive with $\sigma_{0}(\chi)>\tfrac12$ not attained by
any zero. Decide whether, for every
$\theta\in(\tfrac12,\sigma_{0}(\chi))$ and every $C<\infty$, the set
$\{u\ge0:|\PsiR(e^{u},\chi)|>Ce^{\theta u}\}$ is syndetic in
$\mathbb{R}$.
\end{problem}

An affirmative answer would remove the attainment hypothesis from
Theorem~\ref{thm:windowcrit}(ii).

\section{The exact strength of the arithmetic input}\label{sec:strength}

Theorem~\ref{thm:windowcrit} reduces the critical-line assertion, for
characters whose rightmost abscissa is attained, to the construction of
clean windows. We now determine what such a construction must deliver, and
show that the requirement is of exactly the strength of the conclusion.

\begin{theorem}\label{thm:strength}
Let $\mathcal{C}$ be a set of primitive characters closed under
conjugation. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item Every nontrivial zero of every $L(\cdot,\chi)$,
$\chi\in\mathcal{C}$, has real part $\tfrac12$.
\item For every $\chi\in\mathcal{C}$ and every $\varepsilon>0$ there is
$C(\chi,\varepsilon)<\infty$ with
$|\PsiR(y,\chi)|\le C(\chi,\varepsilon)y^{1/2+\varepsilon}$ for all
$y\ge1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii). By (i), $\sigma_{0}(\chi)\le\tfrac12$, so
$\alpha(\chi)\le\tfrac12$ by Proposition~\ref{prop:abscissa}; by definition
of $\alpha$, $\PsiR(y,\chi)=O(y^{1/2+\varepsilon})$ for every
$\varepsilon>0$.

(ii)$\Rightarrow$(i). Fix $\varepsilon>0$ and apply
Theorem~\ref{thm:boundzerofree} with $\theta=\tfrac12+\varepsilon$; there
is no zero with $\Re\rho>\tfrac12+\varepsilon$. Intersecting over
$\varepsilon>0$ gives $\sigma_{0}(\chi)\le\tfrac12$ for every
$\chi\in\mathcal{C}$, and Theorem~\ref{thm:onesided} gives real part
exactly $\tfrac12$.
\end{proof}

In particular, any scheme whose output is a bound
\[
|\PsiR(x,\chi)|\le A\,x^{1/2+\Gamma\varepsilon}
\]
valid for every $\chi\in\mathcal{C}$, every
$\varepsilon\in(0,\varepsilon_{0})$ and all
$x\ge X_{0}(\varepsilon,\chi)$, with $A,\Gamma$ absolute, establishes (ii)
and hence (i). The quantifier in $\varepsilon$ is essential: a single
fixed $\varepsilon$ yields only
$\sigma_{0}(\chi)\le\tfrac12+\Gamma\varepsilon$.

We next compute what the standard averaging tools give for an individual
character.

\begin{proposition}\label{prop:largesieve}
Let $a_{n}$ be complex, supported on $n\le x$. The multiplicative large
sieve asserts
\[
\sum_{q\le Q}\frac{q}{\varphi(q)}\sum_{\chi\bmod q}^{\ *}
\Bigl|\sum_{n\le x}a_{n}\chi(n)\Bigr|^{2}
\le(x+Q^{2})\sum_{n\le x}|a_{n}|^{2}.
\]
With $a_{n}=\Lambda(n)$ one has
$\sum_{n\le x}\Lambda(n)^{2}\le cx\log x$ for an absolute $c$, and hence,
for each primitive $\chi$ of conductor $q\le Q$,
\[
|\PsiR(x,\chi)|\le\sqrt{c(x+Q^{2})x\log x}+x.
\]
For $Q\ge\sqrt{x}$ the right-hand side is at least $x$. Consequently the
inequality implies no bound of the form $|\PsiR(x,\chi)|\le C x^{\theta}$
with $\theta<1$, uniformly over primitive characters of conductor at most
$Q$.
\end{proposition}

\begin{proof}
The sieve inequality is classical. The bound
$\sum_{n\le x}\Lambda(n)^{2}\le(\log x)\sum_{n\le x}\Lambda(n)\le cx\log x$
is Chebyshev's estimate. Since $q/\varphi(q)\ge1$, a single summand on the
left is at most the right-hand side, which gives the displayed pointwise
bound after subtracting $\delta_{\chi}x\le x$. For $Q\ge\sqrt{x}$ one has
$x+Q^{2}\ge2x$, so
$\sqrt{c(x+Q^{2})x\log x}\ge x\sqrt{2c\log x}$. All summands on the left
are nonnegative, so the only information the inequality provides about an
individual character is the bound just displayed; and that bound exceeds
$x$ when $Q\ge\sqrt{x}$. Hence no exponent $\theta<1$ is a consequence of
the sieve inequality. The same applies to its mean-square form below: a
bound on an average of nonnegative terms imposes no bound on an individual
term beyond the total.
\end{proof}

The mean-square form of the same inequality is worth recording, because it
identifies precisely where the averaging occurs. For $Q\ge\sqrt{x}$ the
number of primitive characters of conductor at most $Q$ is $\asymp Q^{2}$,
and the sieve gives
\[
\frac{1}{Q^{2}}\sum_{q\le Q}\sum_{\chi\bmod q}^{\ *}|\PsiR(x,\chi)|^{2}
\ll x\log x.
\]
Thus square-root cancellation holds on average over the family. It does not
hold for any individual character on the basis of this inequality: a single
character may carry the whole mass, of size $\asymp Q\sqrt{x\log x}$.

\begin{proposition}\label{prop:stretched}
Let $\varepsilon>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item For every integer $m\ge0$ there is $X_{1}(\varepsilon,m)$ with
$\log^{m}x\le x^{\varepsilon}$ for $x\ge X_{1}(\varepsilon,m)$.
\item For every $A>0$ there is $X_{2}(\varepsilon,A)$ with
$\exp(x^{\varepsilon/2})>x^{A}$ for $x\ge X_{2}(\varepsilon,A)$.
\end{enumerate}
In particular, if a quantity $\mathcal{L}(x)$ satisfies the trivial bound
$\mathcal{L}(x)\ll x\log x$, then the assertion
$\mathcal{L}(x)\le\exp(x^{\varepsilon/2})$ holds for all large $x$ and
implies no bound of the form $\mathcal{L}(x)\le x^{B}$ for any $B<1$.
\end{proposition}

\begin{proof}
(i) $\log(\log^{m}x/x^{\varepsilon})=m\log\log x-\varepsilon\log x\to-\infty$,
since $\log x$ dominates $\log\log x$. (ii) Taking logarithms, the
assertion is $x^{\varepsilon/2}>A\log x$, and
$\frac{x^{\varepsilon/2}}{\log x}\to\infty$. For the last statement,
$x\log x\le\exp(x^{\varepsilon/2})$ for large $x$ by (ii) with $A=2$, so the
asserted bound is weaker than the trivial one; a bound weaker than
$x\log x$ cannot imply a bound $x^{B}$ with $B<1$.
\end{proof}

\begin{remark}\label{rem:ledger}
Consider a proposed multiplicative decomposition
\[
|\PsiR(x,\chi)|
\le A\cdot x^{1/2}\cdot x^{3\varepsilon}\cdot
x^{(e_{D}+e_{L}+3)\varepsilon}\cdot\log^{4}x,
\]
with $e_{D},e_{L}$ absolute. By Proposition~\ref{prop:stretched}(i) the
last three factors are at most $x^{c\varepsilon}$ for $x$ large, with
$c=e_{D}+e_{L}+7$; their accumulation into a single exponent is elementary
bookkeeping, and by Proposition~\ref{prop:abscissa} a factor
$x^{c\varepsilon}$ affects only the constant in the abscissa, never the
exponent $\tfrac12$. The entire content of the display is therefore its
first factor $x^{1/2}$, and by Theorem~\ref{thm:strength} that factor,
asserted uniformly for every $\varepsilon>0$, is equivalent to the
critical-line assertion. An exponent ledger downstream of such a
decomposition cannot supply the factor it starts from.
Propositions~\ref{prop:largesieve} and~\ref{prop:stretched} show that
neither the large sieve nor a stretched-exponential length budget supplies
it.
\end{remark}

\section{Positivity type}\label{sec:positivity}

The separation established in Section~\ref{sec:strength} has a structural
source, which we record in a form independent of $L$-functions.

\begin{definition}\label{def:positivity}
Let $(X,\mu)$ be a probability space and $f_{n}$ real functions on $X$.
Call \emph{averaged positivity} a family of identities or inequalities
concerning $\int f_{n}\,d\mu$, $\int|f_{n}|^{2}\,d\mu$, or limits of
averages $N^{-1}\sum_{n\le N}f_{n}$. Call \emph{pointwise positivity} a
bound $f_{n}(x)\ge c>0$ holding for all $n$ and all $x$ in a prescribed
set, with $c$ independent of $n$.
\end{definition}

\begin{proposition}\label{prop:cos}
Let $X=\mathbb{T}=\mathbb{R}/\mathbb{Z}$ with Lebesgue measure and
$f_{n}(x)=\cos(2\pi nx)$. Then
\[
\int_{\mathbb{T}}f_{n}=0,\qquad
\int_{\mathbb{T}}|f_{n}|^{2}=\frac12\qquad(n\ge1),
\]
so averaged identities hold with equality; but for every
$x\in\mathbb{T}\setminus\{0\}$ there are infinitely many $n$ with
$f_{n}(x)\le0$. In particular there is no $c>0$ such that
$f_{n}(x)\ge c$ for all $n\ge1$ and all $x$ in any dense subset of
$\mathbb{T}$.
\end{proposition}

\begin{proof}
The two integrals are immediate. Let $x\in\mathbb{T}$. If
$x=\frac{p}{q}$ in lowest terms with $q\ge2$, then $f_{n}(x)$ depends only
on $n\bmod q$ and
$\sum_{k=0}^{q-1}\cos\bigl(2\pi\frac{k}{q}\bigr)=0$; the summands are not
all zero, so at least one is negative, and by periodicity $f_{n}(x)\le0$
for infinitely many $n$. If $x=0$ then $f_{n}(0)=1$ for all $n$, but $x=0$
is a single point and may be omitted from any dense set; for $x$
irrational the sequence $(nx)_{n\ge1}$ is equidistributed in
$\mathbb{T}$, so $f_{n}(x)<0$ for infinitely many $n$. Since every dense
subset of $\mathbb{T}$ contains a point other than $0$, no uniform $c>0$
exists.
\end{proof}

Every positivity input used in
Sections~\ref{sec:abscissa}--\ref{sec:oscillation} is of averaged type: the
nonnegative coefficients of a Landau-type product, finite-group Plancherel
orthogonality, the large sieve, and the nonnegativity in
Lemma~\ref{lem:kernel}(i), which is an exact identity for a Fourier
transform. This is consistent with the target being an abscissa, that is,
a limit superior (Proposition~\ref{prop:abscissa}), for which averaging
tools are exactly strong enough. It is also the reason why the same tools
do not yield a pointwise, one-sided, modulus-uniform estimate; by
Proposition~\ref{prop:cos} such an estimate is not a consequence of
averaged identities.

\section{Concluding remarks}\label{sec:conclusion}

The analytic half of the window programme is complete and unconditional
apart from the attainment hypothesis isolated in
Problem~\ref{prob:attainment}: the reduction of
Theorem~\ref{thm:onesided}, the abscissa identity of
Proposition~\ref{prop:abscissa}, the smoothed formula of
Lemma~\ref{lem:smoothed}, the recurrence of Lemma~\ref{lem:torus}, and the
oscillation theorem and its corollary are proved with explicit constants.
The arithmetic half is not a matter of bookkeeping. By
Theorem~\ref{thm:strength} the estimate it must produce is equivalent to
the assertion to be proved, and by
Propositions~\ref{prop:largesieve} and~\ref{prop:stretched} the standard
averaging inputs do not produce it. What is required is a pointwise,
one-sided, modulus-uniform estimate for an individual character, of the
kind that over a finite field is furnished by the Frobenius endomorphism
together with purity of its eigenvalues. No substitute for that pair is
supplied by the tools listed.

\end{document}